\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[textwidth=5.94in,textheight=8.75in,centering,headheight=14pt,headsep=19pt]{geometry}
\usepackage{enumitem,tikz}
\definecolor{linkblue}{RGB}{24,65,101}
\definecolor{tile}{RGB}{0,93,100}
\definecolor{outer}{RGB}{128,61,20}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  pdfauthor={Vladimir Gorchakov},
  pdftitle={Compact right-angled hyperbolic 4-polytopes and the 120-cell tessellation},
  pdfsubject={Hyperbolic geometry and right-angled Coxeter groups}]{hyperref}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em,itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\HH}{\mathbb H}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\TT}{\mathcal T}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\DeclareMathOperator{\arcosh}{arcosh}
\DeclareMathOperator{\arsinh}{arsinh}
\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\Isom}{Isom}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\lk}{lk}
\DeclareMathOperator{\astv}{ast}
\DeclareMathOperator{\len}{len}
\begin{document}

\title[Compact right-angled hyperbolic 4-polytopes]{Compact right-angled hyperbolic 4-polytopes\\ and the 120-cell tessellation}
\author[V. Gorchakov]{Vladimir Gorchakov}
\address{Department of Mathematics, University of Western Ontario, London, Ontario, Canada}
\email{vgorchak@uwo.ca}
\subjclass[2020]{Primary 51M20, 52B11. Secondary 20F55, 57M50}
\keywords{Right-angled polytope, hyperbolic reflection group, 120-cell, commensurability, flag-no-square sphere}

\begin{abstract}
We prove that every compact right-angled polytope in hyperbolic four-space is a union of chambers of the reflection tessellation by the regular right-angled 120-cell. In particular, its reflection group is conjugate to a finite-index subgroup of the 120-cell reflection group. The proof reduces the problem to a distance estimate for the faces of a right-angled polyhedron in hyperbolic three-space. The volumes are precisely the positive integral multiples of $34\pi^2/3$. The double of the 120-cell is the unique polytope of second smallest volume and the only one with 226 facets.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

A compact convex polytope in hyperbolic space is \emph{right-angled} if all its dihedral angles are $\pi/2$. Reflections in its facets generate a discrete group with the polytope as a fundamental chamber. We write $W_P$ for this group, take all polytopes to be full-dimensional in their ambient spaces and normalize the sectional curvature to $-1$.

In dimension three the theorems of Pogorelov and Andreev give a combinatorial classification of compact right-angled polyhedra \cite{And,Pog,RHD}. Their reflection groups represent infinitely many commensurability classes, even among the L\"obell polyhedra \cite{BD}. We show that in dimension four all compact right-angled polytopes arise in a single reflection tessellation.

Let $Z\subset\HH^4$ be the regular right-angled $120$-cell \cite[\S3]{KP}. A \emph{mirror} is the fixed hyperplane of a reflection. The copies of $Z$ under $W_Z$ form a tessellation denoted by $\TT_Z$.

\begin{theorem}\label{thm:main}
For every compact right-angled polytope $P\subset\HH^4$ there is an isometry $g$ of $\HH^4$ taking all the supporting hyperplanes of its facets to mirrors of $W_Z$. In particular, $gP$ is a finite union of tiles of $\TT_Z$ and
\[
 g W_P g^{-1}\le W_Z,\qquad
 [W_Z:g W_P g^{-1}]=\frac{\Vol(P)}{\Vol(Z)}.
\]
\end{theorem}

Thus all cocompact right-angled reflection groups in $\HH^4$ and their finite-index subgroups lie in a single commensurability class up to conjugacy. For cocompact reflection groups in general, Bogachev, Douba and Raimbault~\cite[Theorem~1.2]{BDR} proved that there are infinitely many such classes in each of $\HH^4$ and $\HH^5$.

Since the orientation-preserving subgroup of $W_Z$ is arithmetic \cite[Lemma~3.3]{ALR}, so is every $W_P$. The common mirror arrangement also allows us to cut $P$ into smaller right-angled polytopes.

Potyagailo and Vinberg \cite[p.~66]{PV} asked whether $120$ is the minimum number of facets of a compact right-angled $4$-polytope. Guo and Zheng \cite[Theorem~1.1 and Corollary~1.2]{GZ} proved that $Z$ uniquely minimizes the number of facets, the other face numbers and the volume. An important step in their proof is a dissection theorem for polytopes whose facets belong to four specified isometry classes \cite[Theorem~7.1]{GZ}. In that setting each cutting section is a single dodecahedron. Theorem~\ref{thm:main} allows arbitrary facets, and a cutting section can itself consist of several dodecahedra.

Write $f_j(P)$ for the number of $j$-faces of $P$. The following result answers Questions~8.2 and~8.3 of \cite{GZ}.

\begin{theorem}\label{thm:volume}
The set of volumes of compact right-angled polytopes in $\HH^4$ is
\[
                        \frac{34\pi^2}{3}\,\ZZ_{>0}.
\]
If $P$ is not isometric to $Z$, then
\[
                  f_3(P)\ge 226,\qquad \Vol(P)\ge\frac{68\pi^2}{3}.
\]
Equality in either bound holds precisely for the union of $Z$ and its reflection across a facet.
\end{theorem}

\begingroup
\emergencystretch=1.5em
The analogous second-volume problem for entirely ideal
right-angled hyperbolic $4$-polytopes was recently
solved by Kolpakov \cite[Theorem~1.2]{Kol26}.
He proved that the second smallest volume is
$8\pi^2/3$, attained uniquely by the double of the
regular ideal right-angled $24$-cell across a facet.
\par
\endgroup

Counting the facets of each tile visible from a fixed point gives the first five distinct numbers of facets, $120,226,332,433,438$ (Corollary~\ref{cor:small}). In particular, two different facet counts occur already at four tiles.

There is also a combinatorial description. Write $K(P)$ for the boundary of the dual polytope, with vertices indexed by the facets of $P$. Thus $K(Z)$ is the boundary of the $600$-cell. Given two simplicial spheres with isomorphic vertex links, the \emph{star connected sum} is obtained by deleting the two open vertex stars and identifying their links by the specified isomorphism, see \cite{KNS}.

\begin{theorem}\label{thm:star}
A simplicial $3$-sphere $K$ is isomorphic to $K(P)$ for a compact right-angled $P\subset\HH^4$ if and only if it is obtained from copies of $K(Z)$ by iterated star connected sums. The number of copies in every such expression is
\[
                  \frac{f_3(K)-4f_0(K)+16}{136}.
\]
\end{theorem}

In Section~\ref{sec:recognition} we give a second recognition criterion. Each vertex link of a flag-no-square PL $3$-sphere determines a marked right-angled polyhedron in $\HH^3$. A triangle of the sphere gives three lengths, one from each of its vertex links. We prove that the sphere is realizable precisely when the three lengths agree at every triangle. The same condition detects when the associated right-angled Coxeter group is virtually a uniform lattice in $\Isom(\HH^4)$. 

\subsection*{Outline of the geometric argument}
Let $D$ be a facet of $Z$ and $\Pi$ a face of $D$. These are the regular right-angled dodecahedron and pentagon. Put
\[
                \varphi=\frac{1+\sqrt5}{2},\qquad
                \ell=\arcosh\varphi .
\]
The edges of $\Pi,D,Z$ have length $\ell$. Call an edge \emph{standard} if its length belongs to $\ell\ZZ_{>0}$, and a positive-dimensional face or polytope standard if every edge is standard. A standard polytope can be placed in the corresponding regular tessellation by following the orthonormal frames at its vertices.

The main step is a three-dimensional statement. For a facet $A$ we denote its supporting hyperplane in the ambient space by $H_A$.

\begin{theorem}\label{thm:local}
Let $B\subset\HH^3$ be a compact right-angled polyhedron. Suppose that there is a point $o\in\operatorname{int}B$ such that
\[
          \sinh\dist(o,H_A)\le1
       \quad\text{for every nonstandard face } A \text{ of } B .
\]
Then $B$ is standard.
\end{theorem}

To see why this particular bound occurs, take an interior point of $P$ and choose a nonstandard facet whose supporting hyperplane is as far from the point as possible. Projection onto that hyperplane gives the hypothesis of Theorem~\ref{thm:local}.

The difficulty is that the bound concerns only some of the faces of $B$. A connected family of standard faces determines a dodecahedral tessellation. We use it to compare the cyclic list of neighbors of a nonstandard face with the five sides of a regular pentagon. A transition between the two types of faces forces five nonstandard faces to occur around one auxiliary pentagon. The sum of their normals bounds the distance to its plane. This makes the angular count uniform, and five orthogonality equations on the cycle then put the remaining side lines on mirrors of the same tessellation.

\section{Mirrors and the reduction to dimension three}\label{sec:prelim}

We use the hyperboloid model
\[
 \HH^n=\{x\in\RR^{n,1}\mid \ip{x}{x}=-1,\ x_0>0\},\qquad
 \ip{x}{y}=-x_0y_0+\sum_{j=1}^n x_jy_j .
\]
For a facet $F$ let $n_F$ be its outward unit spacelike normal. The corresponding half-space has inequality $\ip{x}{n_F}\le0$. On this half-space
\begin{equation}\label{eq:dist}
                 -\ip{x}{n_F}=\sinh\dist(x,H_F).
\end{equation}

We recall some standard facts about compact right-angled polytopes \cite[\S3]{Vin}, \cite[Proposition~4.1]{PV}. Such a polytope is simple, and its positive-dimensional faces are right-angled in their spans. Two distinct facets $E,F$ are either adjacent, in which case $n_E\perp n_F$, or their supporting hyperplanes are ultraparallel and
\[
                  \ip{n_E}{n_F}=-\cosh\dist(H_E,H_F)<-1 .
\]
In particular, two facet planes meeting in hyperbolic space meet along a face of the polytope. Every polygonal face has at least five sides by the hyperbolic angle sum formula.

By the reflection theorem \cite{Davis,Vin}, the images of a compact right-angled polytope under its reflection group tessellate hyperbolic space face to face. We call these images \emph{tiles} and the supporting hyperplanes of a tile its \emph{walls}. At a point in the relative interior of a tile face of codimension $k$, the stabilizer is generated by the $k$ reflections in the incident walls. These act as coordinate sign changes in the normal space. Their only products that are reflections are the individual generators. Consequently all distinct mirrors through a common point are mutually orthogonal. Intersections of mirrors are tiled by faces of the corresponding dimension.

\subsection{The regular tessellations}
Write $\TT_\Pi$ and $\TT_D$ for the tessellations generated by the reflections in the sides of $\Pi$ and the faces of $D$, respectively. We need one distance calculation in $D$. Take its center as $(1,0,0,0)$ and write $r$ for the inradius. The wall normals are
\[
                       (\sinh r,\cosh r\,u),
\]
where $u$ ranges over the vertices of a regular icosahedron on the unit sphere. The scalar products of distinct directions are $1/\sqrt5$, $-1/\sqrt5$ and $-1$. For example, these follow by normalizing the cyclic permutations of $(0,\pm1,\pm\varphi)$. The first value corresponds to adjacent faces and gives $\tanh^2r=1/\sqrt5$. The other two give Lorentz products $-\varphi$ and $-\varphi^2$, respectively. The first type of disjoint pair occurs at the ends of an edge of $D$, whose supporting line is the common perpendicular. Thus its length is $\ell$, and disjoint walls of the same tile are at distance at least
\begin{equation}\label{eq:ell}
                         \ell>\arsinh 1,
\end{equation}
since $\varphi>\sqrt2$.

\begin{lemma}\label{lem:frame}
Let $R$ be $\Pi$, $D$ or $Z$. A compact right-angled polytope of the same dimension as $R$ is standard if and only if it can be placed with all facet planes among the mirrors of $\TT_R$.
\end{lemma}
\begin{proof}
The edge directions at a vertex of a tile form an orthonormal frame. A point with an orthonormal frame determines a unique placement of the tessellation in which these are the outgoing directions at a corner of a tile. Indeed the symmetry group of $R$ acts transitively on the vertices, and the vertex stabilizer acts by all permutations of the incident edges. An isometry fixing a point and its tangent frame is the identity. Independent sign changes select different tiles at the same point by reflection.

Consider an edge of a right-angled polytope. The transverse edge directions at one endpoint are the inward normals of the facets containing the edge. They are constant ambient vectors along the edge in the hyperboloid model, so parallel transport gives the transverse directions at the other endpoint. The longitudinal direction reverses. This rule also holds for a straight path of $k$ consecutive tile edges, since reflection in the end wall continues the path by one edge.

Align a corner of a standard polytope with a tile corner. Along an edge of length $k\ell$ the rule aligns the next corner. The edge graph is connected, so every corner is aligned. At any such corner each facet plane is determined by its incident edge directions, hence is a mirror. Conversely, if the facet planes are mirrors, each edge is the intersection of the polytope with a line tiled by edges of $\TT_R$, and both endpoints are tile vertices. Its length is an integral multiple of $\ell$.
\end{proof}

\begin{lemma}\label{lem:near}
Let $o$ be any point of a closed tile $T$ of $\TT_D$. Any mirror $M$ satisfying $\sinh\dist(o,M)\le1$ is a wall of $T$.
\end{lemma}
\begin{proof}
Otherwise choose a shortest gallery from $T$ to the set of tiles incident to $M$. Let $T'$ be the last tile and $N$ the last crossing mirror. It separates the interiors of $T$ and $T'$. Indeed every gallery must cross each separating mirror, and a generic geodesic segment between interior points crosses precisely these mirrors, once each.

We have $N\ne M$ by minimality. If $N$ met $M$, reflection in $N$ would preserve $M$, so the preceding tile would also have wall $M$. Thus $N$ and $M$ are disjoint walls of $T'$, and $M$ lies on the side of $N$ opposite $T$. By \eqref{eq:ell},
\[
               \dist(o,M)\ge\dist(N,M)\ge\ell>\arsinh 1 .
\]
This is a contradiction.
\end{proof}

\subsection{The farthest facet}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Theorem~\ref{thm:local}]
Suppose $P$ has a nonstandard edge. Fix $p\in\operatorname{int}P$ and, among all facets containing a nonstandard edge, choose $B$ maximizing $r_B=\dist(p,H_B)$. The orthogonal projection of $p$ to $H_B$ is
\[
                      o=\frac{p+\sinh r_B\, n_B}{\cosh r_B}.
\]
It belongs to the relative interior of $B$, since for each other facet $F$ we have $\ip{p}{n_F}<0$ and $\ip{n_B}{n_F}\le0$.

Let $A$ be any nonstandard polygonal face of $B$. The other facet $B'$ of $P$ on $A$ contains the same nonstandard edge of $A$. Hence $r_{B'}\le r_B$. The normal $n_{B'}$ is orthogonal to $n_B$, so it is also the outward unit normal of $A$ in $H_B$. By \eqref{eq:dist},
\[
 \sinh\dist_{H_B}(o,H_B\cap H_{B'})
 =-\ip{o}{n_{B'}}=\frac{\sinh r_{B'}}{\cosh r_B}
 \le\tanh r_B<1 .
\]
Theorem~\ref{thm:local} implies that $B$ is standard, contrary to its choice. Thus every edge of $P$ is standard. Lemma~\ref{lem:frame} gives the required isometry. Since a mirror misses the interior of every tile, the positioned polytope is a union of tiles, finite by compactness and local finiteness. Its generating reflections lie in $W_Z$. Taking covolumes proves the index formula.
\end{proof}

\section{The neighbors of a nonstandard face}\label{sec:neighbors}

Throughout this section and the next, let $B$ and $o$ satisfy the hypotheses of Theorem~\ref{thm:local}. We assume that $B$ has at least one nonstandard face and derive a contradiction. Faces of $B$ in these two sections are two-dimensional unless specified otherwise. Two faces are neighbors if they share an edge.

\begin{lemma}\label{lem:component}
Every connected component of the graph of standard faces of $B$, with edges given by adjacency, determines a tessellation $\TT$ by copies of $D$. The planes of all faces in the component and of all their neighbors are mirrors of $\TT$. Each mirror carries the regular pentagon tessellation induced by $\TT$.
\end{lemma}

\begin{proof}
At a corner of a standard face $U$, take the two outgoing edge directions in $U$ and the inward unit normal to $U$. This gives a corner frame of $B$ and hence a placement of $\TT_D$. Following the edges of $U$ as in Lemma~\ref{lem:frame} aligns the entire frame at every corner of $U$. In particular every plane supporting a neighbor of $U$ is a mirror. Adjacent standard faces give the same placement since at a common vertex they give the same frame up to permutation. This proves the first two assertions.

The faces of the tiles in a mirror are regular pentagons. A tile wall perpendicular to the mirror along a pentagon side acts on the mirror by reflection in that side. These reflections generate the entire planar tessellation, by connectedness across sides.
\end{proof}

For comparison, Guo and Zheng \cite[Lemma~5.2]{GZ} study the components formed by the regular pentagonal faces. Here we allow all standard faces, including polygons with more than five sides.

For each component fix one closed tile $T$ of its tessellation containing $o$. If $o$ is on a mirror we keep this choice throughout the argument.

\subsection{Angles between side normals}
Use coordinates centered at $o=(1,0,0,0)$. Write $n_A=(a,w_A)$ for the outward unit normal of a face of $B$ or a wall of a chosen tile. Thus
\[
       a=-\ip{o}{n_A}=\sinh\dist(o,H_A),\qquad
       |w_A|^2=1+a^2 .
\]
In the Klein ball the half-space has equation $w_A\cdot y\le a$. We shall only need the polygon in $H_A$ when $A$ is a face of $B$, so $a>0$.

Let $E,F$ be two distinct neighbors of $A$, with $n_E=(b,w_E)$ and $n_F=(c,w_F)$. Orthogonality gives $w_A\cdot w_E=ab$. Projecting to the direction space of the affine plane of $A$ gives the outward normal of the side labeled $E$,
\[
                   v_{A,E}=w_E-\frac{ab}{1+a^2}w_A .
\]
Since $v_{A,E}\cdot v_{A,F}=\ip{n_E}{n_F}+bc/(1+a^2)$, the cosine of the angle between these directions is
\begin{equation}\label{eq:angle}
 \cos\theta=
 \frac{bc+(1+a^2)\ip{n_E}{n_F}}
      {\sqrt{1+a^2+b^2}\sqrt{1+a^2+c^2}} .
\end{equation}

The outward normals occur in the cyclic order of the sides of the convex polygon. A \emph{step} is the sector from one normal to the next. Its angle lies in $(0,\pi)$, and all step angles sum to $2\pi$. For a step the neighbors $E,F$ meet, so $\ip{n_E}{n_F}=0$. With $b,c\ge0$ we obtain
\begin{equation}\label{eq:step}
 \theta\le\frac{\pi}{2},\qquad
 \theta>\frac{\pi}{3}\quad\text{if}\quad
                b^2,c^2<1+a^2 .
\end{equation}
Indeed, under the latter hypothesis both factors of the cosine, such as $b/\sqrt{1+a^2+b^2}$, are less than $1/\sqrt2$. This applies in particular if $b,c\le1$. We will use the relative bound in \eqref{eq:step} also for steps of a tile pentagon on $H_A$.

\subsection{Gaps in the cyclic order}
Fix a nonstandard face $A$. In its cyclic list of neighbors retain just the nonstandard ones. Let $d=d(A)$ be their number. For $d\ge2$ the retained directions divide the circle into $d$ sectors. We call a sector \emph{ordinary} if it is a single step, and a \emph{gap} if it contains one or more omitted directions. Write $g=g(A)$ for the number of gaps. The angle of a sector always means the full angle traversed in the chosen order.

\begin{lemma}\label{lem:gap}
For a gap from $E$ to $F$, the planes $H_A,H_E,H_F$ are walls of a common tile $T$ containing $o$ in the tessellation of the intervening standard faces. Their orientations agree with those of the faces of $B$. The side lines of $A$ corresponding to $E,F$ are side lines of the pentagon $T\cap H_A$. If the lines are disjoint, then $\ip{n_E}{n_F}=-\varphi$. In either case the two lines determine the planar tessellation in $H_A$ in which they support sides of a single pentagon.
\end{lemma}
\begin{proof}
The intervening neighbors form a chain of standard faces because consecutive neighbors of $A$ share an edge. Each of $A,E,F$ borders this chain. Hence their planes are mirrors by Lemma~\ref{lem:component}, and walls of $T$ by Lemma~\ref{lem:near} and the three distance bounds. Their half-spaces in $B$ and $T$ contain $o$ in their interiors. The planes of $E$ and $F$ meet $H_A$ orthogonally, giving the stated side lines with the same outward normals in $H_A$.

Two disjoint side lines of a regular right-angled pentagon have a common perpendicular which is the line of the intervening side. The distance is $\ell$, proving the product formula. Their common perpendicular and one of its endpoints specify a corner frame up to signs. For intersecting lines the crossing itself gives such a frame. The uniqueness of the tessellation follows from the frame argument in Lemma~\ref{lem:frame}.
\end{proof}

\begin{lemma}\label{lem:small}
We have $d\ge3$. Every gap has angle greater than $\pi/2$. If $d=3$, all three sectors are gaps.
\end{lemma}
\begin{proof}
If $d\le1$, the standard neighbors form a single chain or cycle. All side lines of $A$ are then mirrors of one planar tessellation by Lemma~\ref{lem:component}. Indeed, any exceptional neighbor is adjacent to an end of the chain. If $d=2$, at least one gap occurs since $A$ has at least five sides. All gaps have the same two bounding lines, hence give the same planar tessellation by Lemma~\ref{lem:gap}. In both cases Lemma~\ref{lem:frame} makes $A$ standard.

Now $d\ge3$, so the sides bounding a gap are nonconsecutive in the full polygon in both directions. Their lines are disjoint. By Lemma~\ref{lem:gap} the numerator of \eqref{eq:angle} is $bc-\varphi(1+a^2)<0$. This gives the claimed lower bound on the angle, even before we know it is less than $\pi$.

Suppose $d=3$. There is at least one gap. If there are one or two gaps, consider the three retained outward normals as vectors in $n_A^\perp$ of signature $(2,1)$. Their Gram matrix has diagonal entries $1$ and off-diagonal entries $0$ for ordinary sectors and $-\varphi$ for gaps. With one gap this is the Gram matrix of three consecutive sides of a regular right-angled pentagon. With two gaps it is that of an adjacent pair and the side disjoint from both. The respective determinants are $1-\varphi^2$ and $1-2\varphi^2$, both nonzero. Thus the two triples of vectors in each comparison are bases related by a Lorentz isometry. Changing its overall sign if needed preserves the unoriented lines and ensures time orientation. The three lines therefore support sides of one regular pentagon. By Lemma~\ref{lem:gap} every gap induces this same planar tessellation. All sides of $A$ are again on its mirrors, which is impossible.
\end{proof}

\section{Five faces around an auxiliary pentagon}\label{sec:cycle}

We first show that a gap at one face propagates to its two bounding neighbors. The point is to keep the \emph{same} intermediate wall throughout this process.

\begin{lemma}\label{lem:two}
A gap at $A$ from $E$ to $F$ spans exactly two steps of the regular pentagon $T\cap H_A$ of Lemma~\ref{lem:gap}.
\end{lemma}
\begin{proof}
The two bounding directions are identical in the original polygon and the tile pentagon, including their signs. They correspond to nonadjacent sides of the pentagon, so the gap spans either two or three steps there. An arc of three steps has angle at least $\pi$, since each of the complementary two steps is at most $\pi/2$ by \eqref{eq:step}.

In the original polygon the complement of the gap has angle greater than $\pi$. Indeed, if $d\ge4$ there are at least three other sectors, each greater than $\pi/3$ by \eqref{eq:step} and Lemma~\ref{lem:small}. If $d=3$ there are two other gaps, each greater than $\pi/2$. The gap thus has angle less than $\pi$, proving the assertion.
\end{proof}

Denote the intermediate wall in Lemma~\ref{lem:two} by $M$. Thus $E,M,F$ give three consecutive sides of the tile pentagon in $H_A$. We use a face label for its plane when referring to walls of $T$. In particular $M$ is a plane, and we make no assumption that it supports a face of $B$.

\begin{lemma}\label{lem:cycle}
The five walls of $T$ adjacent to $M$ support five distinct nonstandard faces $A_i$ of $B$, indexed cyclically by $i\in\ZZ/5\ZZ$. They can be indexed so that $A_{-1}=E$, $A_0=A$, $A_1=F$. At each $A_i$ there is a gap bounded by $A_{i-1}$ and $A_{i+1}$, with the same tile $T$ and the same intermediate wall $M$.
\end{lemma}
\begin{proof}
Let $U$ be the last standard neighbor before $F$ in the gap at $A$. We check which way to turn at $F$. Choose a nonzero Euclidean vector $e$ along the common edge line $H_A\cap H_F$ in the Klein ball. Thus $e$ is perpendicular to both $w_A$ and $w_F$. In the polygon on $H_A$, the steps $U,F$ of $B$ and $M,F$ of $T$ end the same sector. Their initial directions lie on the same side of the line spanned by $v_{A,F}$. Equivalently,
\begin{equation}\label{eq:sign}
                     (e\cdot w_U)(e\cdot w_M)>0 ,
\end{equation}
because projection to $w_A^\perp$ leaves both dot products unchanged. See Figure~\ref{fig:sign}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=.86]
\coordinate (O) at (0,0);
\draw[black,->,thick] (O)--(-38:2.25) node[right] {$F$};
\draw[black,->,thick] (O)--(96:1.72) node[above] {$E$};
\draw[tile,->,thick] (O)--(34:2.08) node[right] {$M$};
\draw[outer,dashed,->,thick] (O)--(9:2.09) node[right] {$U$};
\draw[thin,->] (96:1.36) arc(96:-38:1.36);
\fill (O) circle(.05);
\node[anchor=east,font=\small] at (-.15,0) {$w_A^\perp$};
\end{tikzpicture}\hspace{.65in}
\begin{tikzpicture}[scale=1.1]
\coordinate (A) at (-1.55,0);\coordinate(F) at (1.55,0);
\coordinate (H) at (-.56,1.25);\coordinate (U) at (.71,.94);
\draw[thick,tile] (A)--(H)--(F);
\draw[thick,outer,dashed] (A)--(U)--(F);
\draw[line width=1.2pt,black] (A)--(F);
\fill[black] (A) circle(.05) node[left] {$A$};
\fill[black] (F) circle(.05) node[right] {$F$};
\fill[tile] (H) circle(.05) node[above] {$M$};
\fill[outer] (U) circle(.05) node[above] {$U$};

\end{tikzpicture}
\caption{The sector in the plane of $A$ and the corresponding triples of normal directions, shown schematically. The neighbors $U$ (dashed) and $M$ (solid) lie on the same side of $AF$.}\label{fig:sign}
\end{figure}

The same vector $e$ tests the side of $v_{F,A}$ in the plane of $F$. By simplicity $U$ is immediately next to $A$ in the list at $F$ in $B$, and $M$ is immediately next to $A$ at $F$ in $T$. Since $U$ is standard and $A$ is nonstandard, there is a gap at $F$ starting from $A$ towards $U$. It uses the same component of standard faces, as it contains $U$, and hence the same tile containing $o$. By \eqref{eq:sign} the first tile step goes from $A$ to $M$. By Lemma~\ref{lem:two} its second step goes to the other neighbor of $M$ in the pentagon on $H_F$.

In the pentagon $T\cap M$ this other wall is precisely the next wall after $F$ when coming from $A$. Thus each step of the construction moves to the next side of $T\cap M$ without backtracking. The five side walls are distinct, and a supporting plane of $B$ determines at most one face. Iteration therefore goes around the pentagon and returns to the original faces with the asserted gaps. The five normals have the same signs for $B$ and $T$ since $o$ lies strictly inside the five half-spaces.
\end{proof}

\begin{proposition}\label{prop:count}
At every nonstandard face of $B$ the pair $(d,g)$ is either $(5,0)$ or $(4,1)$.
\end{proposition}
\begin{proof}
Insert the intermediate wall direction in each gap at $A$, using the tile for that gap. By Lemma~\ref{lem:two} this partitions the circle into $d+g$ steps. We claim that every step exceeds $\pi/3$.

For retained directions the distance parameters are at most $1$. For an inserted wall $M$ put $h=\sinh\dist(o,M)$. By \eqref{eq:step} we only need
\begin{equation}\label{eq:height}
                            h^2<1+a^2 .
\end{equation}
Take the five normals $n_i=n_{A_i}$ in Lemma~\ref{lem:cycle}, with $A_0=A$, and put $S=\sum_i n_i$. They are perpendicular to $n_M$. In the pentagon $T\cap M$ consecutive normals are orthogonal and every other pair has product $-\varphi$. Thus
\[
                  \ip{S}{S}=5-10\varphi=-5\sqrt5 .
\]
The vector $o+h n_M$ has squared norm $-1-h^2$ and pairs with $S$ as $o$ does. Reverse Cauchy--Schwarz for these two timelike vectors gives
\[
  5\sqrt5(1+h^2)
       \le \bigg(\sum_i -\ip{o}{n_i}\bigg)^2
       \le (a+4)^2
       \le 9(2+a^2).
\]
The middle inequality uses the other four nonstandard faces. The last follows from $9(2+a^2)-(a+4)^2=2(2a-1)^2$. Since $5\sqrt5>9$, this proves \eqref{eq:height}.

Summing the step angles gives $d+g<6$. By Lemma~\ref{lem:small}, $d=3$ would give three gaps and hence six steps. If $d=4$ there is at least one gap because the polygon has at least five sides. Thus $d+g=5$ and the two stated pairs are the only possibilities.
\end{proof}

\subsection{The orthogonality equations}

\begin{proposition}\label{prop:nogaps}
No nonstandard face of $B$ has a gap.
\end{proposition}
\begin{proof}
Suppose there is a gap, and take $T,M,A_i$ from Lemma~\ref{lem:cycle}. In the dual triangulation of $\partial B$ consider the edge $A_i A_{i+1}$. One of its incident triangles has a standard third vertex in the gap. Write $X_i$ for the third vertex of the other triangle. By Proposition~\ref{prop:count} the gap is unique at both endpoints, so $X_i$ is nonstandard. The four retained neighbors of $A_i$, followed by its standard neighbors, occur in the order
\[
        A_{i-1},\ X_{i-1},\ X_i,\ A_{i+1},\
        \underbrace{U_1,\ldots,U_k}_{\text{gap}},\qquad k\ge1 ,
\]
up to reversal. Here the $U_j$ depend on $i$. In particular $X_{i-1}$ and $X_i$ are consecutive in the full list and share an edge of $B$. Figure~\ref{fig:ring} shows these adjacencies.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.00]
\foreach \i in {0,...,4}{
\pgfmathsetmacro{\ang}{90+72*\i}
\coordinate (a\i) at (\ang:1.23);
\coordinate (x\i) at ({\ang+36}:2.03);
}
\foreach \i in {0,...,4}{
\pgfmathtruncatemacro{\j}{mod(\i+1,5)}
\draw[thick,black] (a\i)--(a\j);
\draw[thick,outer] (a\i)--(x\i)--(a\j) (x\i)--(x\j);
\draw[tile,dashed] (a\i)--(0,0);
}
\foreach \i in {0,...,4}{
\fill[black] (a\i) circle (.062);
\fill[outer] (x\i) circle (.057);}
\fill[tile] (0,0) circle (.06) node[below=2pt,fill=white,inner sep=1pt] {$M$};
\node[font=\small,fill=white,inner sep=0.7pt,above=1.9pt] at (a0) {$A_i$};
\node[above left=-2pt] at (x0) {$X_i$};
\node[above right=-2pt] at (x4) {$X_{i-1}$};
\node[font=\small,fill=white,inner sep=0.7pt,below right=0pt] at (a1) {$A_{i+1}$};
\node[font=\small,fill=white,inner sep=0.7pt,below left=0pt] at (a4) {$A_{i-1}$};

\end{tikzpicture}
\qquad
\begin{tikzpicture}[scale=.88]
\draw[thick,->] (0,-2.21)--(0,2.24) node[right] {$\gamma_i$};
\draw[tile,thick] (-1.26,0)--(1.31,0) node[right] {$M$};
\draw[outer,thick] (-1.26,1.46)--(1.31,1.46) node[right] {$t=\ell$};
\draw[outer,dashed,thick] (-1.26,-1.46)--(1.31,-1.46) node[right] {$t=-\ell$};
\fill (0,0) circle(.054) node[below left] {$p_i$};
\foreach \a in {1.46,-1.46} {\fill[outer] (0,\a) circle(.055);}
\draw[thin] (.2,0)--(.2,.2)--(0,.2);
\end{tikzpicture}
\caption{Solid edges on the left are adjacencies in $B$ and dashed edges are incidences with $M$ in $T$. On the right reflection in $M$ exchanges the two possible planes perpendicular to $\gamma_i$.}\label{fig:ring}
\end{figure}

Let $p_i$ be the vertex $M\cap H_{A_i}\cap H_{A_{i+1}}$ of $T$, viewed as a unit future vector. Parametrize the common line of $H_{A_i}$ and $H_{A_{i+1}}$ by
\[
             \gamma_i(t)=p_i\cosh t+n_M\sinh t .
\]
The plane $H_{X_i}$ cuts this line perpendicularly at some signed parameter $t_i$. Its unit normal is therefore $\pm\gamma_i'(t_i)$. As $\ip{p_{i-1}}{p_i}=-\cosh\ell=-\varphi$, we get
\[
 0=\ip{\gamma_{i-1}'(t_{i-1})}{\gamma_i'(t_i)}
  =\cosh t_{i-1}\cosh t_i-\varphi\sinh t_{i-1}\sinh t_i .
\]
Consequently $s_i=\tanh t_i$ satisfies $s_{i-1}s_i=1/\varphi$. The sequence is both two-periodic and five-periodic, hence constant. Since $\tanh^2\ell=1/\varphi$, either all $t_i=\ell$ or all $t_i=-\ell$.

One choice gives the end walls of the five edges leaving $M$ into $T$. The other gives their reflections in $M$. Both choices consist of mirrors of the same tessellation.

All side lines of $A_i$ now belong to the pentagon tessellation on $H_{A_i}$. Indeed the cycle neighbors are walls of $T$, the two $X$ planes are mirrors by the calculation, and all the $U_j$ belong to the component defining the tessellation. Lemma~\ref{lem:frame} makes $A_i$ standard, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
If there is a nonstandard face then every neighbor of it is nonstandard, by Lemma~\ref{lem:small} and Proposition~\ref{prop:nogaps}. The graph of faces is connected. Thus every face is nonstandard, and Proposition~\ref{prop:count} shows that every face is a pentagon.

For completeness, the dual triangulation is then the icosahedron. Give each triangle the metric of a face of the regular icosahedron projected radially to the unit sphere. Its angles are $2\pi/5$, so each vertex of degree five has total angle $2\pi$. The resulting spherical surface is complete and simply connected, hence isometric to the unit sphere. After aligning one triangle with a face of the spherical icosahedron, the next triangle across each edge is forced by reflection. The triangulations therefore coincide. By uniqueness in Andreev's theorem \cite{And,RHD}, $B$ is isometric to $D$, contradicting nonstandardness. This proves Theorem~\ref{thm:local} and completes the proof of Theorem~\ref{thm:main}.
\end{proof}

\section{Mirror cuts, face numbers and volumes}\label{sec:cuts}

We now work in dimension four. Write $N(P)=f_3(P)$ and let $q(P)$ be the number of tiles in the position given by Theorem~\ref{thm:main}. It is independent of the position by the volume formula in that theorem.

\begin{lemma}\label{lem:glue}
Let $P_1,P_2$ be compact right-angled $4$-polytopes with isometric facets $Q_1,Q_2$. They can be glued by any prescribed isometry $Q_1\to Q_2$ to form a compact convex right-angled polytope $P$. The two gluing facets disappear, and precisely the pairs of facets corresponding to the same face of the common facet merge.
\end{lemma}
\begin{proof}
Place $Q_1$ and $Q_2$ on the same polyhedron $Q$ in a hyperplane $L$ using the given isometry, with the two polytopes on opposite sides of $L$. This is possible since the isometry extends from the interior of the facets to their spans, and then to the ambient space with either choice of normal.

For each polygonal face of $Q$ the supporting hyperplanes of the two incident facets other than $Q$ coincide. Both are perpendicular to $L$ along the plane of that polygon. Their half-spaces agree since both contain $Q$. Within $L$ these half-spaces cut out exactly $Q$. Thus a segment joining points of the two polytopes meets $L$ in $Q$ and lies in the union, proving convexity. If the segment lies in $L$, the same conclusion follows from convexity of $Q$.

At any point of $Q$ the local descriptions of the two polytopes use the same incident inequalities apart from the opposite choices of side of $L$. Their union simply drops this last inequality. The merged facets therefore meet at right angles. A facet disjoint from $Q$ cannot extend across $L$, since its supporting face in the convex union would then meet $Q$. This also rules out further identifications.
\end{proof}

\begin{lemma}\label{lem:cut}
If $q(P)\ge2$, some mirror cuts $P$ into compact right-angled $4$-polytopes $P_1,P_2$ with $q(P)=q(P_1)+q(P_2)$. For any such interior mirror cut with section $Q$,
\begin{equation}\label{eq:facets}
 N(P)=N(P_1)+N(P_2)-f_2(Q)-2,\qquad
 N(P)> \max\{N(P_1),N(P_2)\}.
\end{equation}
\end{lemma}
\begin{proof}
A generic segment between two tile interiors in $P$ exhibits adjacent tiles. The mirror through their common facet crosses the interior of $P$ and cuts no tile interior. The resulting pieces have all their walls among the mirrors of $\TT_Z$, so every pair of intersecting walls is orthogonal. In particular the section is a compact right-angled facet of each piece. The tile counts add, and Lemma~\ref{lem:glue} gives the equality in \eqref{eq:facets}.

Put $m=f_2(Q)$. The polytope $P_2$ has $m$ facets adjacent to $Q$. At each vertex of $Q$ follow the unique edge of $P_2$ leaving $Q$. It is perpendicular to the plane of $Q$ and ends perpendicularly on the plane of another facet, disjoint from $Q$. Indeed the two planes are perpendicular to the same line at distinct points. Different vertices yield distinct end facets by uniqueness of the common perpendicular between ultraparallel hyperplanes. Hence
\[
 N(P_2)\ge 1+m+f_0(Q),\qquad
 N(P)-N(P_1)\ge f_0(Q)-1>0 .
\]
Interchanging the pieces gives the other strict inequality.
\end{proof}

\begin{proposition}\label{prop:euler}
For a compact right-angled $P\subset\HH^4$ we have
\begin{equation}\label{eq:volume}
 q(P)=\frac{f_0(P)-4f_3(P)+16}{136},\qquad
 \Vol(P)=\frac{34\pi^2}{3}\,q(P).
\end{equation}
\end{proposition}
\begin{proof}
By \cite[Proposition~3.2(d)]{KP},
\[
 \Vol(P)=\frac{\pi^2}{12}\bigl(f_0(P)-4f_3(P)+16\bigr).
\]
Since $f_0(Z)=600$ and $f_3(Z)=120$, we obtain $\Vol(Z)=34\pi^2/3$. Theorem~\ref{thm:main} gives $\Vol(P)=q(P)\Vol(Z)$, proving both formulas.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:volume}]
Choose two opposite facets of $Z$. Attach successive copies of $Z$ in a chain, each time gluing to the free opposite facet of the last copy. That facet survives unchanged by Lemma~\ref{lem:glue}. This realizes every positive tile count and hence every volume in the statement.

Two tiles forming a convex union share a facet and are exchanged by reflection in it. All doubles are isometric by regularity, and \eqref{eq:facets} gives $2\cdot120-12-2=226$ facets. If $q(P)>2$, a recursive dissection contains a two-tile piece properly contained in $P$. Strict growth in \eqref{eq:facets} proves the result.
\end{proof}

\subsection{Counting visible facets}

There is a second way to count facets, which gives more information for larger $q$. Fix $p$ in the interior of one tile of $P$. Call a facet of a tile $T\subset P$ \emph{visible} if its hyperplane separates $p$ from the interior of $T$. Let $n_r$ count the tiles with exactly $r$ visible facets. Only the tile containing $p$ has none.

\begin{proposition}\label{prop:visible}
The numbers $n_r$ are independent of $p$ and vanish for $r>4$. Writing $q=q(P)$, we have
\begin{equation}\label{eq:visible}
       N(P)=106q+14-5n_2-9n_3-12n_4 .
\end{equation}
In particular
\[
                   94q+26\le N(P)\le106q+14 .
\]
Equality in the upper bound holds precisely when the graph of tiles joined across facets is a tree.
\end{proposition}
\begin{proof}
The visible facets of any tile meet in a common face. Indeed the exterior half-spaces of two disjoint facets are disjoint. Equivalently, the sum of their outward normals is future timelike, since it has negative square and pairs negatively with an interior point of the tile. Thus all visible normals are pairwise orthogonal. Projecting an interior point to their common perpendicular subspace gives a point of the face, as in the proof of Lemma~\ref{lem:fns} below. This gives $r\le4$.

Let $c_j$ be the number of tile faces of codimension $j$ whose relative interiors lie in $\operatorname{int}P$, including $c_0=q$. We claim
\begin{equation}\label{eq:polyone}
        \sum_{j=0}^4 c_j x^j=\sum_{r=0}^4 n_r(1+x)^r .
\end{equation}
A choice of $j$ visible facets in one tile gives an interior face of codimension $j$. None of its $j$ mirrors can support $P$, since $p$ and the tile lie on opposite sides. Conversely, around each such interior face all $2^j$ orthants occur. Exactly one incident tile lies opposite $p$ across all $j$ mirrors. This proves the identity and the independence of the $n_r$.

Put $(b_0,b_1,b_2,b_3,b_4)=(600,20,5,2,1)$, the vertex counts of the tile faces of successive codimensions. At any tile vertex in $P$ exactly four mirrors meet. Let $m_k$ count the vertices at which $k$ of these mirrors cross the interior of $P$ and the other $4-k$ support $P$. In particular $m_0=f_0(P)$. Counting incidences with the faces counted by $c_j$ gives
\begin{equation}\label{eq:polytwo}
         \sum_{j=0}^4 b_j c_j x^j=\sum_{k=0}^4 m_k(2+x)^k .
\end{equation}
Indeed one chooses $j$ of the $k$ crossing mirrors on which to stay and one of two sides for each remaining crossing mirror. Each supporting mirror permits just the inward side. The coefficient at that vertex is therefore $\binom{k}{j}2^{k-j}$ for $j\le k$.

At $x=-2$ only the actual vertices of $P$ survive on the right of \eqref{eq:polytwo}. Substituting the coefficients from \eqref{eq:polyone} yields
\begin{align*}
 f_0(P)&=\sum_{r=0}^4 n_r\sum_{j=0}^r \binom rj(-2)^j b_j\\
       &=600+560n_1+540n_2+524n_3+512n_4 .
\end{align*}
Now use \eqref{eq:volume} and $q=1+n_1+n_2+n_3+n_4$ to obtain \eqref{eq:visible}. The correction lies between $0$ and $12(q-1)$. The tile graph is connected and has $c_1=\sum_r r n_r$ edges by \eqref{eq:polyone}. Thus it is a tree exactly when $n_2=n_3=n_4=0$.
\end{proof}

\begin{corollary}\label{cor:small}
The first five distinct numbers of facets are
\[
                        120,\quad226,\quad332,\quad433,\quad438.
\]
The value $433$ is attained, up to isometry, only by the four tiles incident to a pentagonal ridge.
\end{corollary}
\begin{proof}
A tile with $r$ visible facets forces at least $2^r$ tiles around their intersection. For $q\le3$ the correction in \eqref{eq:visible} vanishes. For $q=4$ it can be nonzero only when all four tiles surround a single ridge. In this case the tile graph is a square, so $c_1=4$ gives $n_2=1$ and $N(P)=438-5=433$. This configuration exists by doubling $Z$ in a facet and then doubling the result in a merged facet adjacent to the original section. Regularity gives uniqueness. Chains attain $106q+14$ for every $q$, since each gluing removes $14$ facets from the sum. Finally $q\ge5$ implies $N(P)\ge496$.
\end{proof}

\begin{remark}
Equating \eqref{eq:visible} with the result of $q-1$ successive cuts with sections $Q_j$ gives
\[
           \sum_{j=1}^{q-1}\bigl(f_2(Q_j)-12\bigr)=5n_2+9n_3+12n_4 .
\]
Every term on the left is nonnegative by Euler's formula and the bound of five sides per polygon. Equality in $f_2(Q_j)\ge12$ means all faces are pentagons, hence $Q_j\cong D$ by the last argument of Section~\ref{sec:cycle}. Thus the tree case is exactly the case where every section in a recursive dissection is a dodecahedron. This explains the count in \cite[Theorem~7.1]{GZ}.
\end{remark}

\section{Dual spheres and star connected sums}\label{sec:stars}

A simplicial complex $K$ is \emph{flag} if every clique in its graph spans a simplex. It is \emph{flag-no-square} (FNS) if it is flag and its graph has no induced cycle of length four. For $S\subseteq V(K)$ the full subcomplex $K[S]$ consists of the simplices of $K$ contained in $S$.

\begin{lemma}\label{lem:fns}
The dual boundary complex $K(P)$ of a compact right-angled hyperbolic polytope is FNS.
\end{lemma}
\begin{proof}
A clique corresponds to mutually orthogonal facet normals $n_1,\ldots,n_k$. For an interior point $p$, the vector
\[
                         p-\sum_{i=1}^k\ip{p}{n_i}n_i
\]
is timelike, future pointing and perpendicular to the selected normals. Its inner products with every other outward normal are negative, since all off-diagonal products of facet normals are nonpositive. Normalizing gives a point of all the selected facets, proving flagness.

If four facets formed an induced square, the normals of one opposite pair would span a Lorentzian plane, since their inner product is less than $-1$. The other opposite pair would lie in its positive definite orthogonal complement, where two unit vectors cannot have inner product less than $-1$.
\end{proof}

For a vertex $v$ let $L_v=\lk_K v$ and $\astv_v K=K[V(K)\setminus\{v\}]$. Take two disjoint simplicial spheres $K_1,K_2$, vertices $v_i\in K_i$ and a simplicial isomorphism $\psi\colon L_{v_1}\to L_{v_2}$. Following \cite[Definition~1.2 in the preprint]{KNS}, form the \emph{star connected sum}
\[
               K_1\mathbin{\#_\psi}K_2
                =\astv_{v_1}K_1\ \cup_\psi\ \astv_{v_2}K_2 .
\]
Here we take the union of the two sets of simplices after identifying the link vertices.

For flag complexes each vertex link is full on its vertices. Indeed, any simplex on neighbors of $v$ spans a simplex with $v$. Thus the two antistars intersect exactly in the identified link, and the abstract union realizes the topological gluing. For PL spheres the antistars are PL balls with the indicated boundaries, so their union is again a PL sphere. Without fullness the two constructions can differ. For instance, deleting one vertex from each of two triangle boundaries leaves two edges. Identifying their endpoints in pairs gives a circle as a topological gluing, whereas the abstract union has only one edge on the two remaining vertices. Subdividing each remaining edge once before gluing gives a simplicial four-cycle.

\begin{proof}[Proof of Theorem~\ref{thm:star}]
First consider two realizable spheres $K(P_1)$ and $K(P_2)$. The link of a vertex corresponding to a facet $Q_i$ is the dual boundary complex of $Q_i$. An isomorphism of the links is therefore a prescribed combinatorial isomorphism between compact right-angled hyperbolic $3$-polyhedra. By the marked uniqueness part of Andreev's theorem \cite{And,RHD}, this isomorphism is induced by an isometry. Glue by that isometry using Lemma~\ref{lem:glue}.

The new facets are exactly the vertices of the star connected sum. A family of remaining facets meeting in either piece still meets in the union. Conversely, a common point of facets of the union lies in one of the pieces. If it is off the gluing hyperplane, every incident facet is represented in that piece. If it lies on the section, every incident facet has representatives in both pieces by the local description in Lemma~\ref{lem:glue}. Thus the simplex set is exactly the union of the antistars. Induction starting with $K(Z)$ proves realizability of every iterated sum, with no restriction on the chosen link isomorphisms.

Conversely place $P$ as in Theorem~\ref{thm:main}. If $q(P)=1$, we have $K(P)\cong K(Z)$. Otherwise use Lemma~\ref{lem:cut}. Reversing that cut expresses $K(P)$ as a star connected sum of the two smaller dual spheres. Induction completes the construction.

Volumes add at every gluing. Hence the number of copies in any expression is $q(P)$. The formula follows from Proposition~\ref{prop:euler} and the identities $f_0(P)=f_3(K)$ and $f_3(P)=f_0(K)$.
\end{proof}

Theorem~\ref{thm:star} gives a finite combinatorial test for realizability. One checks that $q=(f_3(K)-4f_0(K)+16)/136$ is a positive integer and that $K$ is isomorphic to one of the finitely many iterated star connected sums of $q$ copies of $K(Z)$.

\section{Recognition by marked lengths}\label{sec:recognition}

The preceding test enumerates decompositions. We now give a test using only the individual vertex links and the way their markings overlap. The construction of the polytope from these data is independent of the tessellation theorem.

Let $K$ be a finite FNS PL $3$-sphere. Its right-angled Coxeter group is
\[
 W_K=\big\langle s_v\ (v\in V(K))\ \big|\
        s_v^2=1,\ [s_u,s_v]=1\text{ for }\{u,v\}\in K\big\rangle .
\]
For a full subcomplex $L$ we identify $W_L$ with the subgroup generated by its vertices. The natural map is injective since killing the other generators gives a retraction.

The link $L_v$ of each vertex is a full FNS $2$-sphere. By Steinitz's theorem it is the dual boundary complex of a simple $3$-polytope. The right-angled case of the theorems of Pogorelov and Andreev \cite{And,Pog} (see also \cite[Theorem~1.4]{RHD}) gives a unique marked compact right-angled polyhedron $Q_v\subset\HH^3$ up to isometry. Its faces are labeled by the vertices of $L_v$.

Let $\tau=\{u,v,w\}$ be a triangle. Its link is a pair of vertices $x,y$, nonadjacent by flagness. In $Q_v$ denote by $d_v(\tau)$ the length of the edge shared by the faces $u$ and $w$. The faces $x,y$ meet its supporting line perpendicularly at the two endpoints. Thus for the action of $W_{L_v}$ by reflections in $Q_v$ we have
\begin{equation}\label{eq:length}
 g_\tau=s_xs_y,\qquad
 d_v(\tau)=\tfrac12\len_{\HH^3}(g_\tau),\qquad
 \len_X(g)=\inf_{p\in X}\dist_X(p,gp).
\end{equation}
Indeed the product translates the common perpendicular by twice the distance, and orthogonal projection to this invariant line cannot increase displacement. The other ordering of $x,y$ gives the inverse element. Crucially, $g_\tau$ is the same element of $W_K$ for all three choices of vertex of $\tau$, once the ordering has been fixed.

\begin{theorem}\label{thm:recognition}
For an FNS PL $3$-sphere $K$ the following conditions are equivalent.
\begin{enumerate}
\item $K\cong K(P)$ for a compact right-angled $P\subset\HH^4$.
\item For every triangle $\tau=\{u,v,w\}$ of $K$,
\begin{equation}\label{eq:match}
                         d_u(\tau)=d_v(\tau)=d_w(\tau).
\end{equation}
\item $W_K$ is isomorphic to a finite-index subgroup of $W_Z$.
\item $W_K$ and $W_Z$ are abstractly commensurable.
\item Some finite-index subgroup of $W_K$ is isomorphic to a uniform lattice in $\Isom(\HH^4)$.
\end{enumerate}
In this case the marked realization is unique up to isometry. The common value in \eqref{eq:match} is the length of the edge dual to $\tau$.
\end{theorem}

Here abstract commensurability means that the two groups contain isomorphic subgroups of finite index. We first prove the equivalence of the two geometric conditions.

\subsection{Developing the dual cellulation}

\begin{proof}[Proof of \textup{(i)} $\Longleftrightarrow$ \textup{(ii)} and uniqueness]
In a realization, the facet labeled $v$ is isometric to $Q_v$ with its marking. The three lengths for $\tau$ therefore measure the same edge.

Conversely assume \eqref{eq:match}. Use the dual cellulation $S$ of $|K|$, obtained from the closed dual blocks in the barycentric subdivision. Its vertices correspond to tetrahedra, its edges to triangles and its polygonal faces to edges of $K$. The closed $3$-cell $F_v$ dual to $v$ has the face poset of $Q_v$. Assign each edge of $S$ its common length. On $F_u\cap F_v$ the polygons from $Q_u$ and $Q_v$ are isometric with the given marking. Indeed, they have the same cyclic sequence of side lengths and all angles are right angles. Fixing the initial point, the direction of the first side and the inward side determines each successive segment of a convex polygon. The isometries agree on common edges by their endpoint markings. We may thus use the $Q_v$ as metric cells of $S$.

At the vertex dual to a tetrahedron $\sigma$ choose a point $p\in\HH^4$ and an orthonormal frame $(e_i)_{i\in\sigma}$ for the outgoing edges. The edge dropping $i$ goes to the vertex dual to
\[
                   \sigma'=(\sigma\setminus\{i\})\cup\{j\}.
\]
Travel its assigned length from $p$ in direction $e_i$. Transport the other three vectors parallel along this segment, and take $e_j$ to be the negative of the transported $e_i$. The reverse step is the inverse operation.

Around a polygon dual to $\{u,v\}$ the two moving directions lie in a fixed totally geodesic plane. The backward direction of the edge just traversed and the next outgoing direction are the two directions of the corner frame of the marked polygon. This follows at the first corner by the choice of frame, and at successive corners because a side's inward unit normal in the plane is parallel along that side. Hence the construction traces exactly the prescribed polygon. The two moving directions return to their starting positions with their original labels. The vectors $e_u,e_v$ are parallel normal fields of the plane, represented by constant vectors in the hyperboloid model. Thus transport around every polygon is the identity on the point and the full frame. Since $\pi_1(S^{(2)})=\pi_1(S^3)=1$, this gives a well-defined point and labeled frame at every vertex, independently of the path.

Place each $Q_v$ in the totally geodesic $3$-space determined by its three tangent directions at one vertex. Along its edges the rule for transporting the three directions is exactly the one above, by orthogonality of its faces. The fourth direction $e_v$ stays normal to this space. Connectedness gives agreement with all the prescribed vertices and frames. On a shared polygon the two placements agree pointwise since they agree on its vertices. We have obtained a continuous piecewise geodesic map $S\to\HH^4$.

In the Klein model the four edge rays at each vertex span a simplicial cone. Near the vertex the four incident $3$-cells form its boundary. At a point in the relative interior of a face, the local model is obtained from the cone at one of its vertices by dropping the inequalities that are strict at that point. Thus the map is a locally convex immersion, strictly convex at every vertex. The induced Euclidean path metric is complete by compactness of $S$.

By van Heijenoort's theorem \cite{VH}, the map embeds $S$ as the boundary of a convex body. This body is the convex hull of the image vertices, hence a polytope in the open Klein ball. The images of the $3$-cells are precisely its facets, since adjacent cells lie in distinct hyperplanes. The original frames give hyperbolic dihedral angles of $\pi/2$.

Finally, a single point and labeled frame determine the entire development. Any two such initial data are related by an isometry of $\HH^4$, proving marked uniqueness.
\end{proof}

\subsection{Recovering the lengths from a lattice}

\begin{lemma}\label{lem:central}
For $W=W_K$ the centralizer of $s_v$ is
\[
                       C_W(s_v)=\langle s_v\rangle\times W_{L_v}.
\]
If $\Gamma\le W$ is torsion-free of finite index, then $\Gamma_v=\Gamma\cap C_W(s_v)$ projects isomorphically onto a finite-index subgroup of $W_{L_v}$. In particular it is the fundamental group of a closed hyperbolic $3$-manifold.
\end{lemma}
\begin{proof}
The presentation gives an amalgamated free product
\[
 W=W_{\astv_v K}*_{W_{L_v}}
                \bigl(\langle s_v\rangle\times W_{L_v}\bigr).
\]
In its Bass--Serre tree the element $s_v$ fixes the vertex of the second factor. It fixes no edge since every conjugate of $W_{L_v}$ has trivial $v$-coordinate in the abelianization. Thus the fixed vertex is unique. The centralizer preserves it, and the whole second factor commutes with $s_v$. Projection to $W_{L_v}$ has finite kernel, trivial on $\Gamma_v$, and its image there has finite index. Use the reflection action on $\HH^3$ with chamber $Q_v$ to obtain the last assertion.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:recognition}]
Under \textup{(i)} the reflection presentation identifies $W_K$ with $W_P$. Theorem~\ref{thm:main} gives \textup{(iii)}, which implies \textup{(iv)}. Since $W_Z$ is a uniform lattice, \textup{(iv)} implies \textup{(v)}.

Assume \textup{(v)}. Take the normal core in $W=W_K$ of the given finite-index subgroup and intersect it with the kernel of abelianization of $W$. This gives a torsion-free normal subgroup $\Gamma$ of finite index with a faithful uniform lattice representation $\rho$ in $\Isom(\HH^4)$. Indeed every finite subgroup of $W$ is conjugate into a finite special subgroup \cite{Davis}, and abelianization is injective on each such subgroup.

By Mostow rigidity \cite{Mos}, conjugation by $s_v$ on $\Gamma$ is induced by a unique isometry $r_v$ of $\HH^4$, so
\[
            r_v\rho(\gamma)r_v^{-1}=\rho(s_v\gamma s_v)
                     \quad(\gamma\in\Gamma).
\]
Uniqueness gives $r_v^2=1$. The isometry $r_v$ is nontrivial, since otherwise $\Gamma=\Gamma_v$, contradicting Lemma~\ref{lem:central}. Indeed a closed aspherical $4$-manifold group has nonzero fourth homology over $\FF_2$, whereas a closed aspherical $3$-manifold group has zero fourth homology.

The fixed set $H_v=\Fix(r_v)$ is a nonempty proper totally geodesic subspace, as one sees by taking the midpoint of an orbit and linearizing there. The group $\rho(\Gamma_v)$ preserves $H_v$ and acts freely and properly on it. Thus $H_v/\rho(\Gamma_v)$ is an aspherical manifold with fundamental group $\Gamma_v$. Its third homology over $\FF_2$ is nonzero by Lemma~\ref{lem:central}. This forces $\dim H_v=3$ and the quotient to be compact, since a connected noncompact $3$-manifold has zero ordinary top homology. In particular $r_v$ is reflection in $H_v$.

There are now two marked closed hyperbolic $3$-manifolds with group $\Gamma_v$, obtained from $H_v$ and from $Q_v$ via the projection in Lemma~\ref{lem:central}. By Mostow rigidity in dimension three their marked translation lengths agree. Lengths on $H_v$ also agree with ambient lengths in $\HH^4$, by equivariant nearest-point projection.

For a triangle $\tau=\{u,v,w\}$ with link $\{x,y\}$, take $k>0$ with $g_\tau^k\in\Gamma$. Both $s_x$ and $s_y$ commute with the generators of $\tau$, so this power belongs to $\Gamma_u\cap\Gamma_v\cap\Gamma_w$. Its projection to each link group is still $(s_xs_y)^k$. The product acts by translation on its axis in each link representation. Taking the $k$th power multiplies this translation distance by $k$. Thus \eqref{eq:length} gives
\[
       \len_{\HH^4}\bigl(\rho(g_\tau^k)\bigr)
        =2k\,d_u(\tau)=2k\,d_v(\tau)=2k\,d_w(\tau).
\]
Dividing by $2k$ proves \textup{(ii)}.
\end{proof}

\section*{Use of generative AI}
This is a preliminary draft prepared with 
assistance from ChatGPT, which was used in developing
and checking the mathematical arguments and in drafting
the manuscript.

\end{document}